\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{The Greedy Algorithm for Predicted Job Lengths\\Is Not Within a Constant Factor of the Best Extra Cost}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study deterministic non-clairvoyant scheduling of $n$ jobs on one machine to minimize the total completion time when a length is predicted for every job. For a given prediction $y$ and robustness $R$, the best possible consistency is given by a linear program of polynomial size, and its excess over the optimum is the best extra cost. The greedy algorithm that follows the predicted order as fast as the robustness allows is optimal in the worst case over all predictions, and it was asked whether its extra cost on correct predictions is always within a constant factor of the best extra cost for the given prediction. We show that it is not. For every integer $R\ge5$ we give a prediction with $n=3R$ jobs, $R$ of length $1$ followed by $2R$ of length $R^2/2$, on which the greedy extra cost exceeds $R/2$ while the best extra cost at robustness $R$ is below $11/2$. The ratio of the two extra costs therefore exceeds $R/11=n/33$. The argument for greedy uses only the robustness invariant, the completion order and the equal service of waiting jobs, and the plan for the best cost is checked by an explicit slack computation. The question for a fixed robustness is left open.
\end{abstract}

\section{Introduction}

A single machine has to process $n$ jobs, all available at time $0$, with total completion time $\sum_j C_j$ as the objective. The machine may be shared and interrupted at no cost. The lengths $x_1,\dots,x_n$ are unknown until a job completes, but a length $y_j$ is predicted for every job. For known lengths $u$ the optimum is $\Phi(u)=\sum_j u_j+\sum_{a<b}\min\{u_a,u_b\}$. The \emph{consistency} for a prediction $y$ is the worst ratio to $\Phi(x)$ when $x=y$, and the \emph{robustness} is the worst ratio to $\Phi(x)$ over all $x$.

The best trade-off between the two over all predictions is known: robustness $R>2$ can be combined with the consistency $c(R)=R\bigl(1-(1-\frac{R+2}{R^2})^{R/(R+2)}\bigr)$ and not with a smaller one \cite{BP26}. The algorithm of \cite{BP26} attaining it follows the predicted order as fast as a robustness invariant allows and gives equal service to all waiting jobs otherwise; we call it \emph{greedy}. A worst-case curve does not say how good an algorithm is for the prediction at hand. The notion of strong optimality asks for the best trade-off for every single prediction, and for deterministic algorithms it was shown in \cite{A26} that, for each prediction $y$ and each $R$, the best consistency $B_y(R)$ is the value of a linear program of polynomial size. The same paper observes on numerical examples that greedy comes close to the best, and asks whether the extra cost of greedy is always within a constant factor of the best extra cost (\cite{A26}, Section 11, item 5).

\paragraph{Previous best bounds.} In the numerical examples of \cite{A26} the greedy extra cost is at most $14\%$ larger than the best one, and one four-job prediction, $y=(1,3,4,5)$ with $R=9/4$, is given on which greedy is slightly worse than the best plan. No upper or lower bound on the ratio of the extra costs for all predictions is stated. To our knowledge the unbounded growth shown here is new.

\paragraph{Result.} The extra cost of an algorithm on correct predictions is its cost minus $\Phi(y)$.

\begin{theorem}\label{thm:main}
Let $R\ge5$ be an integer, $n=3R$, and let $y$ consist of $R$ jobs of length $1$ followed by $2R$ jobs of length $R^2/2$. The greedy algorithm with robustness $R$ has extra cost larger than $R/2$ on $y$, while the best extra cost at robustness $R$ is smaller than $11/2$. Hence the ratio of the two extra costs is larger than $R/11=n/33$, and no constant independent of $R$ and $n$ bounds it.
\end{theorem}

Both extra costs are taken at the same robustness $R$ and for the same prediction, so dividing both by $\Phi(y)$ does not change the ratio. The relative extra cost of both algorithms on this family tends to $0$ as $R$ grows, since greedy is $c(R)$-consistent with $c(R)=1+O(R^{-2})$ \cite{BP26}. The family has one value of $n$ for every $R$; whether the ratio stays bounded for a fixed $R$ when $n$ and $y$ vary is not decided here, and no upper bound on the ratio is given.

\section{Preliminaries}

Let $y_1\le\dots\le y_n$ and let $R$ satisfy $r_n\le R\le n$, where $r_n<2$ is the robustness of Round-Robin. By \cite{A26} the best consistency for robustness $R$ is $B_y(R)=\mathrm{LP}(y,R)/\Phi(y)$, where $\mathrm{LP}(y,R)$ is the optimal value of the following program. Choose vectors $u^1,\dots,u^n\in\mathbb R^n$ with
\[
0\le u^1_j\le u^2_j\le\dots\le u^n_j\le y_j,\qquad u^i_j=y_j\ (j\le i),\qquad H_i\le R\,\Phi(u^i)\quad(1\le i\le n),
\]
where $T_i=\sum_j u^i_j$ and $H_i=T_1+\dots+T_{i-1}+(n-i+1)T_i$, and minimize $\sum_iT_i$. Here $u^i$ is the service vector at the completion of job $i$ on correct predictions and $T_i$ is the completion time of job $i$. A feasible choice is a \emph{plan}. Since the machine is never idle, $\sum_iT_i=\sum_i\sum_ju^i_j$ and $\Phi(y)=\sum_j(n-j+1)y_j$ for sorted $y$, so the extra cost of a plan is
\begin{equation}\label{eq:extra}
E=\sum_iT_i-\Phi(y)=\sum_{i<j}u^i_j,
\end{equation}
the service that jobs receive before the jobs ahead of them in the order have completed.

On correct predictions the greedy algorithm completes the jobs in the order $1,\dots,n$, all jobs still waiting have a common service level $\ell(t)$ that never decreases, and the invariant $F(t)\le R\,\Phi(e(t))$ holds at all times, where $e(t)$ is the service vector and $F(t)$ the cost if all jobs stopped at time $t$ \cite{BP26}. At the completion of job $i$ the invariant reads $H_i\le R\,\Phi(e)$.

\section{Proof of the theorem}

Put $m=2R-1$, $h=1/R^2$ and $Y=R^2/2$.

\subsection{The greedy extra cost}

Let $\ell$ be the common level of the $m$ waiting jobs when job $R+1$ completes at time $T=T_{R+1}$. If $\ell\ge1$, then by \eqref{eq:extra} and the sum below the extra cost is at least $\ell mR\ge R(2R-1)>R/2$. Let $\ell<1$. The service vector $e$ at this moment has $R$ entries $1$, one entry $Y$ and $m$ entries $\ell$. The machine has been busy, so $T=R+Y+m\ell$. Each of the first $R$ jobs has length $1$, so $T_a\ge a$ for $a\le R$, and
\[
H_{R+1}\ge \tfrac{R(R+1)}2+2R\,(R+Y+m\ell).
\]
Summing in sorted order (the $m$ levels, the $R$ ones, $Y$),
\[
\Phi(e)=\tfrac{R(R+1)}2+R+Y+\ell m\,(2R+1).
\]
Inserting $Y=R^2/2$, the invariant $H_{R+1}\le R\,\Phi(e)$ becomes $R^2+R/2\le \ell m\,\bigl(R(2R+1)-2R\bigr)=\ell m\,R(2R-1)$, that is
\[
\ell m\ \ge\ \frac{R+1/2}{2R-1}\ >\ \frac12 .
\]
From the completion of job $R+1$ on, each of the $n-i$ jobs waiting at the completion of job $i$ has service at least $\ell$, because the level does not decrease. By \eqref{eq:extra},
\[
E_{\mathrm{greedy}}\ \ge\ \ell\sum_{i=R+1}^{n-1}(n-i)=\ell\,\frac{m(m+1)}2=\ell mR\ >\ \frac R2 .
\]

\subsection{A plan with small extra cost}

Define $u^i_j=y_j$ for $j\le i$ and $u^i_j=h$ for $j>i$, except that $u^{R+1}_{R+2}=1$. Thus $u^i_{R+2}=h$ for $i\le R$, equals $1$ for $i=R+1$ and equals $y_{R+2}$ for $i\ge R+2$. The vectors are monotone in $i$, bounded by $y$, and equal to $y_j$ for $j\le i$. By \eqref{eq:extra} the extra cost is
\[
E=h\,\frac{n(n-1)}2+(1-h)=\frac{11}2-\frac3{2R}-\frac1{R^2}<\frac{11}2 .
\]
It remains to check $S_i:=R\,\Phi(u^i)-H_i\ge0$ for all $i$. Write $q=n-i$ and
\[
L_i=h\Bigl[R\,q\bigl(n-\tfrac{q-1}2\bigr)-\tfrac{q(q+1)}2-\tfrac{n(n-1)}2\Bigr].
\]
Direct computation of $\Phi(u^i)$ and $H_i$ gives the following.
\begin{itemize}
\item $i=R+1$: $S_i=\tfrac{7R}2-\tfrac{15}2+\tfrac3{2R}>0$. Without the unit of service and the levels the deficit is $R^2+R/2$; the unit of service repays $R(R+2)-2R=R^2$ and the levels repay the rest.
\item $i=R+k$, $k\ge2$: $S_i=\tfrac{R^3-R}2+R^2k-2R^2+\tfrac{R^2}4\,k\,[(R+1)k-3R-1]+L_i-(1-h)$. Since $R\,q\,(n-\frac{q-1}2)\ge \frac{q(q+1)}2$, we have $L_i-(1-h)\ge -E>-\frac{11}2$. The remaining part equals $R(R-1)/2\ge10$ at $k=2$ and is larger for $k\ge3$. Hence $S_i>0$.
\item $i\le R$: $S_i=\tfrac i2\,[(R+1)i-5R-1]+L_i$. For $i\ge5$ both terms are nonnegative ($q\ge2R$). For $i=1,2,3,4$ the first term equals $-2R,\ -3R+1,\ -3R+3,\ -2R+6$ and $L_i$ equals $4.5R-7.5+\{2/R,\ 3/R-1/R^2,\ 3/R-3/R^2,\ 2/R-6/R^2\}$; the smallest sum is at $i=2$, namely $1.5R-6.5+3/R-1/R^2>0$ for $R\ge4$.
\end{itemize}
So the plan is feasible for $R\ge5$, and the best extra cost is at most $E<11/2$. It is positive because $R<n$ \cite{A26}. Together with the bound for greedy the ratio exceeds $(R/2)/(11/2)=R/11$. \hfill$\square$

\begin{remark}
Both algorithms must repay the same deficit of order $R^2$ before the long jobs. The plan gives one unit of service to the next long job, which delays one job. Greedy spreads its service equally over the $2R-1$ waiting long jobs, which delays about $R$ jobs on average. The bound for greedy uses only the invariant, the completion order and the common level, so it applies to every $R$-robust deterministic rule that completes the jobs in the predicted order and keeps the waiting jobs at a common level.
\end{remark}

\section{Numerical values}

The following values were computed in exact rational arithmetic (greedy extra cost, extra cost of the plan, lower bound for the ratio).
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$R$ & $n$ & greedy & plan & ratio $\ge$\\
\midrule
9 & 27 & 6.9628 & 5.3210 & 1.309\\
10 & 30 & 7.4290 & 5.3400 & 1.391\\
20 & 60 & 12.2893 & 5.4225 & 2.266\\
40 & 120 & 22.2261 & 5.4619 & 4.069\\
100 & 300 & 52.1900 & 5.4849 & 9.515\\
\bottomrule
\end{tabular}
\end{center}
For $R=14$ the linear program gives the best extra cost $4.03$ against $9.35$ for greedy. The greedy implementation reproduces the four-job example of \cite{A26}, where the cost is $26+196/143$ for $y=(1,3,4,5)$ and $R=9/4$. Scripts for all numbers are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/predicted-lengths-greedy-extra-cost}.

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{A26} S.~Agrawal. Strongly optimal deterministic non-clairvoyant scheduling with predicted job lengths. Zenodo, record 25610919, 2026.
\bibitem{BP26} Z.~Benomar and V.~Perchet. Pareto-optimal non-clairvoyant scheduling with predictions. arXiv:2610.32503, 2026.
\end{thebibliography}
\end{document}